\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[hmargin=0.87in,vmargin=0.77in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,xcolor,hyperref}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{174D78}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdfauthor={Elazar Gershuni},
pdftitle={An exponential lower bound for max-plus Howard iteration}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\repo}{https://github.com/elazarg/multitubes/blob/77af76ca0a611fab2cc407d55435b57fb92f0c04}
\begin{document}
\begin{center}
{\Large\bfseries An exponential lower bound for max-plus Howard iteration}\\[5pt]
Elazar Gershuni \quad {\small\href{mailto:elazarg@gmail.com}{\nolinkurl{elazarg@gmail.com}}}
\end{center}
\begin{abstract}
Cochet-Terrasson, Cohen, Gaubert, Mc Gettrick and Quadrat asked whether their
max-plus version of Howard's algorithm takes polynomially many iterations in the
number of arcs. A family with $55d$ vertices and $146d$ arcs forces exactly
$6\cdot2^d+3$ improvements from a prescribed initial policy, for every permitted
tie-breaking rule. Two rings encode a binary counter. A private gate at each
exit from the first ring forces the algorithm to carry out every increment.
\end{abstract}

\section{The algorithm and the lower bound}
Each finite entry $A_{vt}$ gives an arc $v\to t$ of weight $A_{vt}$.
On a strongly connected graph the max-plus eigenvalue is the largest cycle mean.
On a graph with $E$ arcs, each iteration of the Cochet-Terrasson et al.\
(CCGMQ) algorithm uses $O(E)$ arithmetic operations and comparisons.
They conjectured an iteration count polynomial in $E$~\cite{ccgmq}.

A policy chooses one outgoing arc at each vertex. Following it from $v$ reaches
a cycle. Write $\eta(v)$ for that cycle's mean. A bias $h$ satisfies
\[
 h(v)=w(v,t)-\eta(v)+h(t)
 \qquad\text{on each policy arc }v\to t.
\]
At the initial evaluation, each cycle's reference vertex receives an arbitrary
bias. After each policy change, evaluation copies the previous bias at a reference
vertex of every cycle in the new policy, including newly formed cycles. The policy equations then
determine the other biases~\cite[Algorithms 4.1 and 4.4]{ccgmq}. If some vertex has a successor with strictly greater gain, every such
vertex switches to a successor of largest gain, and all others keep their arcs.
Otherwise each vertex maximizes $w(v,t)-\eta(t)+h(t)$ over successors of equal
gain, switching only for a strict improvement. The algorithm stops when neither
case changes the policy. The first case permits arbitrary choices among
successors of largest gain.

\begin{theorem}[Multitubes, gated lower bound~\cite{mt}]
For every integer $d\ge2$ there is a strongly connected max-plus matrix with
$55d$ rows, $146d$ finite entries and a specified initial policy such that
every admissible run makes exactly $6\cdot2^d+3$ strict policy improvements.
All finite entries can be positive integers with $O(d)$ bits.
\end{theorem}

CCGMQ allow an arbitrary initial policy. The specified one therefore refutes
their conjecture even with at most three finite entries per row.
For both the multigraph and its max-plus matrix, the Lean development proves
that a terminating run exists, every run from the specified start follows the
same policy sequence, and termination occurs at the stated count~\cite{mt}.
We state the forced-passage lemma below and sketch its decisive comparisons.

Zhong and Ye's two-ring counter uses a lexicographic rule~\cite{zy}. At a
vertex with two exits into a higher-gain ring, that rule compares the exits'
bias appraisals. CCGMQ permits either exit. We give the vertex one exit to a private
gate and put the two destinations at the gate. A bias step settles the gate's
choice before the gain step sends the vertex through it.

\paragraph{The two-bit run.} With $d=2$ there are 110 vertices and 292 finite
entries. The table gives the unique policy cycle after each group of three
improvements. The bits are written most significant first.
\begin{center}\small
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Improvements & 0 & 3 & 6 & 9 & 12 & 15 & 18 & 21\\
Cycle & $A_{00}$ & $B_{00}$ & $A_{01}$ & $B_{01}$ &
$A_{10}$ & $B_{10}$ & $A_{11}$ & $B_{11}$\\
Mean in units of $1/96$ & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7\\
\bottomrule
\end{tabular}
\end{center}
At improvement 10 the counter carries from $01$ to $10$, opening a lap in
$A$. Improvement 11 closes the twelve-arc lap with bias advantage
$12(4/96-3/96)=1/8$. Improvement 12 sends $B$ to the new cycle.
Six further improvements after $B_{11}$ give 27 in all.

\newpage
\section{The counter}
Ring $A$ has $d$ blocks and ring $B$ has $3d$. A block consists of a head and
two lanes $p=0,1$ of five vertices $j=0,\ldots,4$, with root $j=0$. A lane
vertex can reset to its head for weight $-24$ or advance along its lane for
weight zero. The last advance goes to the head and pays $r^p$. A head can
enter either root of the next block for zero. Block indices wrap in their own
ring. For $0\le i<d$, put
\[
 f_i=2^{i-d},\qquad \varepsilon=\frac{3}{d2^{d+1}},\qquad K_k=64(k-4d).
\]
\begin{center}
\begin{tabular}{c@{\qquad}rr}
\toprule Block & $r^0$ & $r^1$\\\midrule
$A_i$ & $0$ & $f_i$\\
$B_i$ & $0$ & $0$\\
$B_{d+i}$ & $-16$ & $0$\\
$B_{2d+i}$ & $16+\varepsilon$ & $3f_i+\varepsilon$\\\bottomrule
\end{tabular}
\end{center}
Each vertex also has an exit. In $B_k$, put $i=k\bmod d$. The exit of $(p,j)$
goes to root $p$ of $A_i$ for $K_k+j$. The head exits to the head of
$A_{i-1}$ for $K_k+24$. In $A_i$ each exit goes for zero to its own gate.
The lane gate has two moves, to root $p$ of $B_{d+i}$ for $K_i+j$ and to root
$1-p$ of $B_i$ for $K_i+j+8$. The head gate goes to the heads of $B_{d+i-1}$
and $B_{i-1}$ for $K_i+24$ and $K_i+32$, respectively. Each move takes one
time unit.

\begin{center}
\begin{tikzpicture}[x=0.91cm,y=0.75cm,>=Stealth,
  every node/.style={font=\small}, flow/.style={->,thin}]
  \node (in) at (0,0) {$H_{i-1}$};
  \node (out) at (5,0) {$H_i$};
  \foreach \p/\y in {0/.49,1/-.49}{
    \foreach \j in {0,...,4}{
      \node[circle,draw=ink,fill=white,inner sep=1.5pt,font=\scriptsize]
        (s\p\j) at (1+.73*\j,\y) {$\j$};
    }
    \draw[flow] (in)--(s\p0);
    \foreach \j/\k in {0/1,1/2,2/3,3/4}{\draw[flow] (s\p\j)--(s\p\k);}
    \draw[flow] (s\p4)--(out);
  }
  \node (lane) at (6.2,0) {$(p,j)$};
  \node[draw=ink,rounded corners=2pt,inner sep=3pt] (gate) at (7.65,0) {gate};
  \node[anchor=west] (b) at (8.8,.49) {$B_{d+i}$, root $p$};
  \node[anchor=west] (a) at (8.8,-.49) {$B_i$, root $1-p$};
  \draw[flow] (lane)--node[above,font=\scriptsize] {$0$}(gate);
  \draw[flow] (gate)--(b.west); \draw[flow] (gate)--(a.west);
\end{tikzpicture}

{\small Left, advancing through block $i$ on either lane. Each circled vertex can
also reset to $H_i$. Right, the exit from a single lane vertex in $A_i$.}
\end{center}

Initially the $A$ heads choose lane zero, lane-zero vertices advance, and lane-one
vertices reset. All $B$ vertices exit and every gate takes its first move. To form the
matrix, retain the heavier of parallel arcs and map the initial policy by
successor. There are $44d$ ring vertices and $11d$ gates. The multigraph's
$154d$ moves give $146d$ matrix entries because reset and last advance have
the same successor in both lanes of every block.

The merge changes the initial evaluation. At $j=4$ in lane one of each $A_i$,
the initial reset of weight $-24$ becomes the advance of weight $f_i$. Thus
the advancing suffix in each such lane has lengths $1,2,3$ through the first
two improvements, versus $0,1,2$ in the multigraph. The roots still reset at
both evaluations that build $B$, preserving its lane and gate comparisons.
At the first gain step all $A$ vertices exit. From then on the policies
agree by successor, and every last lane vertex that stays in its ring advances.

For a binary word of value $l=\sum_i2^i b_i$, cycle $C_{2l}$ follows lane $b_i$
in $A_i$. Cycle $C_{2l+1}$ follows that lane in all three copies of bit $i$ in
$B$. A selected lane takes six moves per block. Summing the table gives
\[
 \mu(C_{2l})=\frac{l\,2^{-d}}{6d},\qquad
 \mu(C_{2l+1})=\frac{(l+1/2)\,2^{-d}}{6d}.
\]
In the multigraph, at each passage boundary, all vertices of the inactive ring exit. In the active
ring the final two vertices of each opposite lane advance and the others reset
(initially all reset). When $B$ is active each gate has
already chosen a destination of maximum bias appraisal.

\begin{lemma}[Forced passage and termination~\cite{mt}]
In the multigraph run, after $3k$ improvements the unique policy cycle is
$C_k$, for $0\le k\le 2^{d+1}-1$. Between consecutive such policies there
are two forced bias improvements and one forced gain improvement. After the
last encoded cycle there are precisely six further forced improvements, ending
at a stationary policy. Every switching vertex has a unique maximizing move.
At a tie for the best bias appraisal the current move is retained. The
matrix has the same passages and tail length.
\end{lemma}

\newpage
\section{Why the counter advances}
Every bias step starts with a single policy cycle. Changing its reference
bias adds the same constant at every vertex, preserving all comparisons.
Two cycles coexist only before a gain step, where the rule compares successor
means alone. This accounts for normalization independence throughout the run.

Suppose $B$ carries word $b$ with cycle mean $\mu$, and $A$ is about to be built. Let
$X_k$ be the bias at the selected root of $B_k$ and $r_k$ its last-advance
weight. The bias equation around one block gives
$X_{k+1}-X_k=6\mu-r_k$. If $z_i$ is the number of zero bits below $i$ and
$u=6d\mu\in(0,1)$, summing over $d$ consecutive blocks gives
\[
 X_{d+i}-X_i=u+16z_i.
\]
A resetting opposite root lies $P_k=24+r_k-4\mu>7$ below the selected root.
Substitution gives the best gate score on lane $b_i$ of $A_i$ minus the best on its opposite,
\[
 \min\{P_{d+i},\;16z_i+u-8\}.
\]
This is negative exactly when $z_i=0$. Hence bit $i$ flips exactly when every
lower bit is one. In the reverse passage, the direct exits from $B$ to $A$
copy each selected bit to its three $B$ blocks.

\paragraph{Gate choices at closure.}
The first bias improvement opens a lap along the selected lanes. The second
closes it with advantage $s(\mu_{\rm new}-\mu_{\rm old})>0$, by summing the bias
equation around the $s$-arc lap. When the new lap is in $B$, each $A$ gate
chooses its move using the open-lap biases. That choice must still be optimal
after closure. Let $\nu$ denote the old mean on the open lap and the new mean after
closure. Substitution of the exit weights gives the difference between the
first and second gate appraisals at either evaluation~\cite{mt}.
\[
\begin{array}{ll}
\text{lane }p=b_i & 16z_i+6d\nu+16-4\nu,\\
\text{lane }p\ne b_i & 16(z_i-1-b_i)+(6d+4)\nu,\\
\text{head of }A_i,\ i>0 & 16z_i+6d\nu-8 .
\end{array}
\]
Here $0\le6d\nu<1$ and $0\le(6d+4)\nu<2$. The first row is positive,
and the sign of the third depends only on whether $z_i=0$. At the head
of $A_0$ the closed-lap expression is $6d\nu-8$. On the open lap it has
an additional term $18d(\mu_{\rm new}-\mu_{\rm old})=3/2^{d+1}<1$.
Both are negative. In the second row a tie is possible only in the initial
passage, where $\nu=0$ and $z_i=1+b_i$. The gate retains its first move,
which the positive new mean makes strictly best. Thus every gate's choice
on the open lap is optimal after closure. Each vertex in the old ring now
has a unique exit into the higher-gain basin, forcing the gain step.

At the all-ones word, the next $A$ cycle would have mean zero, so the closing move loses and the lap
stays open. Three improvements complete the opposite lanes of $B$. The fourth
selects its optimal cycle, of mean $(16+\varepsilon)/18$. Its new biases
determine the gate choices on the fifth improvement and the remaining $A$-head
switches on the sixth.

\begin{proof}[Proof of Theorem 1]
There are $2^{d+1}$ encoded cycles and hence $2^{d+1}-1$ passages. Lemma~2
gives $3(2^{d+1}-1)+6=6\cdot2^d+3$ improvements. Replace each weight $w$
by $Q(w+256d)+2$, where $Q=d2^{d+1}$. This gives integers of $O(d)$ bits,
all at least two. A common positive scaling and shift preserve every comparison.
An explicit sparse arc list storing each weight separately has length
$L=\Theta(d^2)$ bits, since $\Theta(d)$ formerly zero weights now use
$\Theta(d)$ bits apiece. The count is therefore $2^{\Theta(\sqrt L)}$.
\end{proof}

\newpage
\section{Weight magnitude and further consequences}
\paragraph{How many weight bits suffice?}
Take $d=k^2$, $k\ge2$, and attach a directed cycle of unit-weight arcs at a gate
$v$, adding $q$ vertices to reach $N=55d\,2^k$. Number the new vertices last
and start with the original policy. Each new vertex has one outgoing arc, so
it never switches. While $v$ uses an original arc, all original policy walks
stay in the original graph. The new vertices lead back to $v$ with gain
$\eta(v)\ge2$. The new arc at $v$ therefore offers the same gain, and its bias
appraisal is $h(v)+(q+1)(1-\eta(v))<h(v)$. Neither phase selects it.
By induction the original vertices make exactly the same switches through
termination. For a cycle attached at any vertex, Lean proves the exact count
of $6\cdot2^d+3$ improvements on $55d+q$ vertices~\cite[Corollary H]{mt}.
The graph remains sparse and strongly connected. Substituting $d=k^2$ and
$N=55k^2\,2^k$ gives $\log N=\Theta(k)$. Thus the weights have $O(\log^2 N)$
bits and the run has $2^{\Theta(\log^2 N)}=N^{\Theta(\log N)}$ improvements.

On a strongly connected $N$-vertex graph the top gain rises within every
$2N-1$ improvements~\cite[Theorem C]{mt}. With integer weights
in $[1,W]$, a simple cycle of length $j$ has mean $s/j$ with $1\le s\le jW$.
There are $O(WN^2)$ such means and hence $O(WN^3)$ improvements. In particular,
$O(\log N)$ bits per integer weight guarantee a polynomial bound, and
$O(\log^2 N)$ bits give an upper bound of $N^{O(\log N)}$.

\paragraph{Discounted affine and Riccati networks.}
The counter also transfers, by perturbation and discounting, to networks
with discounted affine or strictly concave Riccati edge maps. Initially each
vertex chooses its floor. At each improvement, every vertex with a strictly
better incoming edge switches simultaneously to a best edge. A gadget installs
the prescribed policy in one improvement, giving exactly $6\cdot2^d+4$
improvements in each $209d$-vertex family~\cite{mt}.

\end{document}